\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\om}{\omega}
\newcommand{\Th}{\Theta}
\newcommand{\EE}{\mathbb E}

\DeclareMathOperator{\KL}{KL}
\DeclareMathOperator{\diag}{diag}
\newcommand{\R}{R_0}
\title{Discrete-time epidemic models: when $\R>1$ gives a globally stable endemic level, and when it does not}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In the discrete-time SIR model with births and deaths, $S'=1-m+mSe^{-bI}$, $I'=mS(1-e^{-bI})+mkI$, it was conjectured in 2021 that $\R>1$ always implies global stability of the endemic equilibrium. We prove the conjecture. The function $S-S^*\ln S+I-I^*\ln I$ decreases along every orbit with $S,I>0$ outside the endemic equilibrium.

The same method gives a threshold theorem for any number of groups with an irreducible contact structure, any finite network of infected stages, several susceptible subclasses per group, and escape probabilities of mixed-Poisson form. If $\R\le1$ the infection dies out. If $\R>1$ the endemic equilibrium is unique and attracts every orbit that starts with all classes positive.

For a general escape function we give the exact inequality under which this Lyapunov function works. For one group and an arbitrary generation interval we give a sharp condition for local stability. It shows that Poisson escape is the borderline: for every sufficiently regular escape function that is less convex at zero than the Poisson one, there is an SEIR map with $\R>1$ and an unstable endemic equilibrium.

With slow loss of immunity the endemic equilibrium stays globally stable. With immunity of exactly two steps and no mortality it is unstable for every $\R>3+e/(e-1)\approx4.582$.
\end{abstract}

\section{Introduction}

Consider a population with discrete time steps in which each individual survives a step with probability $m$, and a susceptible individual escapes infection during one step with probability $e^{-bI}$. With constant population size 1 the SIR model with births and deaths is
\begin{equation}\label{sir}
S'=1-m+mSe^{-bI},\qquad I'=mS(1-e^{-bI})+mkI,\qquad 0<m<1,\ 0\le k\le1,\ b>0 .
\end{equation}
Here $k$ is the probability to stay infectious. The basic reproduction number is $\R=bm/(1-mk)$. In \cite{schreiber} it was conjectured that $\R>1$ always implies global stability of the endemic equilibrium $(S^*,I^*)$. This was proved there on an open set of parameters that contains the case $k=1$ of no recovery. For $\R\le1$ the infection dies out.

In continuous time, threshold theorems of this kind are proved with Lyapunov functions built from $u-1-\ln u$, for example for age-of-infection models \cite{meehan}. A discrete step mixes infection, survival and recovery, so the infinitesimal computation does not carry over directly. The discrete-time framework with a general generation interval is described in \cite{diekmann}.

\paragraph{Results.} Theorem \ref{thm:main} is a threshold theorem for a class of models that contains \eqref{sir}, the SEIR map, every finitely supported or phase-type generation interval, disease-induced death with mass-action force, negative binomial escape (individual differences in exposure), and vaccines that are leaky or wane. For \eqref{sir} it proves the conjecture. The class does not contain loss of immunity after infection.

Theorem \ref{thm:K} determines for which escape functions the Lyapunov function works in the SIR map. The answer is an inequality between a relative entropy and the logarithm. Theorem \ref{thm:local} is a sharp local stability condition for one group and an arbitrary generation interval. Corollary \ref{cor:poisson} and Examples \ref{ex:min} to \ref{ex:sirs} show that the assumptions matter. Theorem \ref{thm:slow} treats slow loss of immunity.

\paragraph{Notation.} Let $g(u)=u-1-\ln u\ge0$, which is zero only at $u=1$, and $h(u)=(1-e^{-u})/u$ with $h(0)=1$. \emph{AM-GM} stands for $-\ln\sum_aw_az_a\le-\sum_aw_a\ln z_a$ with weights $w_a\ge0$ of sum 1. A prime denotes the next time step, except for derivatives of functions of one variable, where the meaning is clear. The spectral radius is $\rho(\cdot)$.

\section{The model and the threshold theorem}

There are groups $i=1,\dots,n$. Group $i$ has susceptible subclasses $k\in K_i$ (vaccinated, waned, different behaviour), and $i(k)$ is the group of $k$. There are $d$ infected states $x=(x_1,\dots,x_d)$, which are any stages in any groups. One step is
\begin{align}
S_k'&=\Lambda_k+\sum_{l\in K_{i(k)}}P_{kl}S_lG_l(x),\label{S}\\
x_j'&=\sum_lA_{jl}x_l+\sum_kb_{j,i(k)}\,p_kS_kF_k(x),\qquad F_k=1-G_k,\quad p_k=\sum_lP_{lk}.\label{x}
\end{align}
Here $P_{kl}=0$ if $k$ and $l$ belong to different groups. We assume the following.
\begin{itemize}
\item[(A1)] $\Lambda,P,A,b\ge0$, $0\le p_k<1$ (mortality), $\rho(A)<1$, and no column of $b$ is zero.
\item[(A2)] Escape is mixed Poisson: $G_k(x)=\EE\exp(-\Th_k\cdot x)$ with a random vector $\Th_k\in[0,\infty)^d$ of finite mean $\bar\Th_k$.
\item[(A3)] $S^0=(I-P)^{-1}\Lambda>0$.
\item[(A4)] With $B_{jk}=b_{j,i(k)}p_k$ and the matrix $\bar\Th$ with rows $\bar\Th_k$, the matrix $M_0=A+B\diag(S^0)\bar\Th$ is irreducible. For $d=1$ this means $M_0>0$.
\end{itemize}
A constant $\Th_k$ gives Poisson escape, a Gamma variable gives negative binomial escape, and $\Th_k=0$ is a perfectly protected subclass. Infected states that can never be reached, or never lead to further infection, are removed first. The basic reproduction number is $\R=\rho\bigl((I-A)^{-1}B\diag(S^0)\bar\Th\bigr)$, and $\R-1$ and $\rho(M_0)-1$ have the same sign.

The vector $b$ depends only on the group. So a breakthrough infection has the same course and infectivity as any other infection in the group, and vaccines that change this are not covered. Susceptibles that move between groups with different $b$, and incidence $I/N$ with disease-induced death, are not covered either.

\begin{theorem}[threshold theorem]\label{thm:main}
Assume \emph{(A1)} to \emph{(A4)}.
\begin{itemize}
\item[(a)] If $\R\le1$, then $(S^0,0)$ is stable and every orbit with $S(0),x(0)\ge0$ converges to it.
\item[(b)] If $\R>1$, there is exactly one equilibrium $(S^*,x^*)$ with $x^*\ne0$. It is positive, stable, and attracts every orbit with $S(0)>0$, $x(0)>0$. If $M_0$ is primitive, $S(0)>0$ and $x(0)\ne0$ is enough.
\end{itemize}
\end{theorem}

For \eqref{sir} we have $n=d=1$, $P=m$, $A=mk$, $\Lambda=1-m$ and $\Th=b$, so the conjecture holds.

\section{The key inequality}

\begin{lemma}\label{lem:key}
Fix $k$ and drop it from the notation. Let $x^*>0$, $E=G(x^*)$, $F^*=1-E$, $H_j(x)=\EE[\Th_jh(\Th\cdot x)]$, $\kappa_j=H_j(x^*)$ and $\om_j=x_j^*\kappa_j$. Then $\sum_j\om_j=F^*$, and for all $x>0$
\begin{equation}\label{key}
\KL(x):=-E\ln\frac{G(x)}E-F^*\ln\frac{F(x)}{F^*}\ \le\ \sum_j\om_j\,g\!\left(\frac{x_j}{x_j^*}\right).
\end{equation}
Equality implies $F(x)=F^*$, and $x_j=x_j^*$ for all $j$ with $\om_j>0$. For $\Th=0$ both sides are read as $0$.
\end{lemma}

The left side is the relative entropy of the escape probability at $x^*$ with respect to that at $x$.

\begin{proof}
Since $1-e^{-u}=uh(u)$, we have $F(x)=\sum_jx_jH_j(x)$, hence $\sum_j\om_j=F^*$. Put $y_j=x_j/x_j^*$. Then $F(x)/F^*=\sum_j(\om_j/F^*)\,y_jH_j(x)/H_j(x^*)$, and AM-GM gives
\[ -F^*\ln\frac{F(x)}{F^*}\le-\sum_j\om_j\Bigl[\ln y_j+\ln\frac{H_j(x)}{H_j(x^*)}\Bigr]. \]
The functions $G$ and $H_j(x)=\EE\int_0^1\Th_je^{-t\Th\cdot x}\,dt$ are mixtures of exponentials, hence log-convex. So $-\ln G$ and $-\ln H_j$ lie below their tangents at $x^*$. Therefore
\[ D(x):=\KL(x)-\sum_j\om_jg(y_j)\le L\cdot(x-x^*) \]
with a constant vector $L$ and equality at $x^*$. Both sides are differentiable at the interior point $x^*$, so $L=\nabla D(x^*)$. This gradient is zero, because the relative entropy has a critical point where the two distributions agree and $g'(1)=0$. So $D\le0$.

If equality holds, $\ln H_j$ is affine on the segment from $x^*$ to $x$ for each $j$ with $\om_j>0$. By the equality case of H\"older's inequality, $t\,\Th\cdot(x-x^*)$ is then almost surely constant under the measure $\Th_j\,dt\,d\mathbb P$, so $\Th\cdot(x-x^*)=0$ almost surely on $\{\Th_j>0\}$. Hence $G(x)=E$ and $H_j(x)=H_j(x^*)$. Equality in AM-GM makes all $y_j$ with $\om_j>0$ equal, and their common value is $F(x)/F^*=1$.
\end{proof}

\section{Proof of Theorem \ref{thm:main}}

\paragraph{Bounds.} From \eqref{S}, $S(t+1)\le PS(t)+\Lambda$, so $S$ is bounded and $\limsup S\le S^0$. Then $x$ is bounded, since $\rho(A)<1$. By (A3) no row of $(\Lambda,P)$ is zero, so $S>0$ is preserved, and $S(t)>0$ for large $t$ for every $S(0)\ge0$. The matrix $M_0$ has no zero row or column. So $S>0$, $x>0$ is preserved, and $S>0$, $x\ne0$ implies $x'\ne0$. For $S>0$ the support of $x'$ equals that of $M_0x$. If $M_0$ is primitive, $x(t)>0$ follows for large $t$ from $S(0)>0$, $x(0)\ne0$.

\paragraph{Existence for $\R>1$.} For $x\ge0$ let $S(x)=(I-P\diag G(x))^{-1}\Lambda$. Then $0<S(x)\le S^0$, and $S(x)\to S^0$ as $x\to0$. Equilibria are the fixed points of $T(x)=Ax+B\diag(S(x))F(x)$. With $X=(I-A)^{-1}BS^0$, $T$ maps $\{0\le x\le X\}$ into itself. Since $F_k(x)\ge\sum_jx_j\EE[\Th_{kj}e^{-|\Th_k||x|}]$, and this expectation tends to $\bar\Th_{kj}$ by monotone convergence, for each $\varepsilon>0$ there is $r>0$ with $T(x)\ge(1-\varepsilon)M_0x$ for $|x|\le r$. Let $\ell>0$ be the left Perron vector of $M_0$, and choose $\varepsilon$ with $(1-\varepsilon)\rho(M_0)\ge1$. The support of $T(x)$ is that of $M_0x$, so $T(x)\ne0$ for $x\ne0$, and $\ell\cdot T$ has a positive minimum $\delta_0$ on $\{0\le x\le X,|x|\ge r\}$. For small $0<\delta\le\delta_0$ the set $\{0\le x\le X,\ \ell\cdot x\ge\delta\}$ is nonempty, compact, convex and invariant under $T$. Brouwer's theorem gives a fixed point $x^*\ne0$. Its support is invariant under the irreducible pattern of $M_0$, so $x^*>0$. Let $S^*=S(x^*)>0$.

\paragraph{The Lyapunov function.} Let $\om_{kj},\kappa_{kj},E_k,F_k^*$ be the quantities of Lemma \ref{lem:key} for the class $k$, and $M=A+B\diag(S^*)\kappa$. The equilibrium equation is $Mx^*=x^*$. The matrix $M$ has the zero pattern of $M_0$, so it is irreducible, and its positive eigenvector shows $\rho(M)=1$. Let $\eta>0$ be the left Perron vector, $\eta^{T}M=\eta^{T}$. Put $c_k=(\eta^{T}b)_{i(k)}>0$ and
\begin{equation}\label{V}
V=\sum_kc_kS_k^*\,g(S_k/S_k^*)+\sum_j\eta_jx_j^*\,g(x_j/x_j^*).
\end{equation}
Since $c$ is constant on each group,
\begin{equation}\label{match}
\sum_lc_lP_{lk}=c_kp_k=\sum_j\eta_jB_{jk}.
\end{equation}
Let $s_k=S_k/S_k^*$, $y_j=x_j/x_j^*$ and $Q_k=c_kp_kS_k^*$. We claim
\begin{equation}\label{dV}
V'-V\le-\sum_kc_k(1-p_k)S_k^*\,g(s_k)+\sum_kQ_k\Bigl[\KL_k(x)-\sum_j\om_{kj}g(y_j)\Bigr]\le0 .
\end{equation}

\begin{proof}[Proof of \eqref{dV}]
Write $s_k'=w_k+\sum_l\pi_{kl}s_lG_l/E_l$ with $w_k=\Lambda_k/S_k^*$ and $\pi_{kl}=P_{kl}S_l^*E_l/S_k^*$. These weights sum to 1. AM-GM for $s_k'/s_k$ gives
\[ -\ln\frac{s_k'}{s_k}\le w_k\ln s_k-\sum_l\pi_{kl}\Bigl[\ln\frac{s_lG_l}{E_l}-\ln s_k\Bigr]. \]
Multiply by $c_kS_k^*$ and sum. By \eqref{match}, $\sum_kc_kS_k^*\pi_{kl}=Q_lE_l$. So the $S$-part of $V'-V$ is at most
\[ \sum_k\Bigl\{c_kS_k^*w_k+Q_k\Bigl[s_kG_k-E_k\ln\frac{s_kG_k}{E_k}\Bigr]-c_kS_k^*(s_k-\ln s_k)\Bigr\}. \]
Next write $y_j'=\sum_la_{jl}y_l+\sum_k\alpha_{jk}s_kF_k/F_k^*$ with $a_{jl}=A_{jl}x_l^*/x_j^*$ and $\alpha_{jk}=B_{jk}S_k^*F_k^*/x_j^*$. These weights sum to 1 as well, and classes with $F_k^*=0$ do not appear. We apply AM-GM to $y_j'/y_j$, multiply by $\eta_jx_j^*$ and sum. By \eqref{match}, $\sum_j\eta_jx_j^*\alpha_{jk}=Q_kF_k^*$, so the $x$-part is at most
\[ \sum_kQ_k\Bigl[s_kF_k-F_k^*\ln\frac{s_kF_k}{F_k^*}\Bigr]+\sum_j\eta_jx_j^*\Bigl\{\sum_la_{jl}(y_l-\ln y_l)-(y_j-\ln y_j)\Bigr\}. \]
Now add both bounds. Since $G_k+F_k=1$, the products $s_kG_k$ and $s_kF_k$ add up to $s_k$. The terms in $s_k$ are $Q_k(s_k-\ln s_k)-c_kS_k^*(s_k-\ln s_k)=-c_k(1-p_k)S_k^*(g(s_k)+1)$. The terms in $G_k,F_k$ are $Q_k\KL_k$. In the last sum use $u-\ln u=g(u)+1$ and $\sum_la_{jl}=1-\sum_k\alpha_{jk}$. It equals
\[ \sum_j\Bigl[\sum_l\eta_lA_{lj}-\eta_j\Bigr]x_j^*g(y_j)-\sum_kQ_kF_k^* , \]
and $\eta^{T}(I-A)=\eta^{T}B\diag(S^*)\kappa=\bigl(\sum_kQ_k\kappa_{kj}\bigr)_j$ turns the first part into $-\sum_kQ_k\sum_j\om_{kj}g(y_j)$. The constants cancel: by \eqref{S} and \eqref{match}, $\sum_kc_kS_k^*w_k=\sum_k(c_kS_k^*-Q_kE_k)$, so
\[ \sum_k\bigl[c_kS_k^*w_k-c_k(1-p_k)S_k^*-Q_kF_k^*\bigr]=0 . \]
This is the first inequality of \eqref{dV}. The second is Lemma \ref{lem:key}.
\end{proof}

\paragraph{Conclusion of (b).} $V$ is continuous on the open orthant, tends to infinity at its boundary and at infinity, and vanishes only at the equilibrium. So $V'\le V$ gives stability, and orbits stay in compact subsets of the open orthant. By LaSalle's principle the omega-limit set is a compact invariant set on which $V'=V$. There \eqref{dV} gives $s_k=1$ for all $k$, since $p_k<1$, and Lemma \ref{lem:key} gives $F_k(x)=F_k^*$ for all $k$ with $Q_k>0$. So $x'=Ax+B\diag(S^*)F^*$ along bounded two-sided orbits, and $\rho(A)<1$ gives $x=x^*$. Any equilibrium with $x\ne0$ is positive, so it is attracted to $(S^*,x^*)$ and equal to it. If $M_0$ is primitive, orbits with $S(0)>0$, $x(0)\ne0$ become positive.

Without primitivity there can be cycles on the boundary. An SEIR map with one latent and one infectious step, started without infectious individuals, has new infections only at every second step. Such cycles attract no orbit from the interior.

\paragraph{Proof of (a).} Let $\ell>0$ with $\ell^{T}M_0=\rho\,\ell^{T}$, $\rho=\rho(M_0)\le1$, $c_k=(\ell^{T}b)_{i(k)}$, $Q_k=c_kp_kS_k^0$, $s_k=S_k/S_k^0$ and $V_0=\sum_kc_kS_k^0g(s_k)+\ell\cdot x$. After finitely many steps $S>0$. The computation above with $E_k=1$, $F_k^*=0$ gives
\[ V_0'-V_0\le-\sum_kc_k(1-p_k)S_k^0g(s_k)+\sum_kQ_k(-s_kF_k-\ln G_k)+\sum_kQ_ks_kF_k+\ell^{T}(A-I)x . \]
Jensen's inequality gives $-\ln G_k(x)\le\bar\Th_k\cdot x$, and $\sum_kQ_k\bar\Th_k=\ell^{T}B\diag(S^0)\bar\Th$. So
\[ V_0'-V_0\le-\sum_kc_k(1-p_k)S_k^0g(s_k)-(1-\rho)\,\ell\cdot x\le0 . \]
$V_0$ is positive definite at $(S^0,0)$, so this point is stable. On the limit set $S=S^0$ for all time, so $P\diag(S^0)F(x)=0$ and $F_k(x)=0$ whenever $p_k>0$. There are no new infections, $x'=Ax$, and $x=0$ on bounded two-sided orbits. This includes $\R=1$. \qed

\section{The exact condition for this Lyapunov function}

Consider the SIR map with a general escape function,
\begin{equation}\label{gen}
S'=1-m+mS\,G(bI),\qquad I'=mS\,F(bI)+mkI,\qquad G=1-F,
\end{equation}
where $F$ is continuous, $F(0)=0$, and $0<F(z)<1$ for $z>0$. For $z,z^*>0$ let
\[ \Phi(z;z^*)=\KL\bigl(F(z^*)\,\|\,F(z)\bigr)-F(z^*)\,g(z/z^*),\qquad \KL(p\|q)=p\ln\tfrac pq+(1-p)\ln\tfrac{1-p}{1-q}, \]
and consider the condition
\begin{equation*}\tag{K}
\Phi(z;z^*)\le0\quad\text{for all }z,z^*>0 .
\end{equation*}

\begin{theorem}\label{thm:K}
\begin{itemize}
\item[(i)] Under \emph{(K)} an endemic equilibrium of \eqref{gen} is globally stable for $S(0),I(0)>0$ whenever it exists.
\item[(ii)] $V=S-S^*\ln S+I-I^*\ln I$ is nonincreasing for all $m,k,b$ for which an endemic equilibrium exists if and only if \emph{(K)} holds.
\item[(iii)] If $F$ is twice continuously differentiable, \emph{(K)} implies $a(z)^2\le1-F(z)$ for all $z>0$, where $a(z)=zF'(z)/F(z)$. This is necessary but not sufficient.
\end{itemize}
\end{theorem}

\begin{proof}
The derivation of \eqref{dV} uses no property of $F$. With $s=S/S^*$, $z=bI$, $z^*=bI^*$ it gives
\begin{equation}\label{dVsir}
V'-V\le-(1-m)S^*g(s)+mS^*\,\Phi(z;z^*).
\end{equation}

(i) By \eqref{dVsir} and (K), $V$ is nonincreasing. On the limit set $s=1$ at all times, so $S^*=1-m+mS^*G$, which gives $G=G(z^*)$ and $F=F(z^*)$. Then $I'=mS^*F(z^*)+mkI$ on bounded two-sided orbits, so $I=I^*$.

(ii) One direction is \eqref{dVsir}. Now let $\Phi(z;z^*)>0$ for one pair. Let $k=0$, $E=1-F(z^*)$, $F^*=F(z^*)$, $S^*=(1-m)/(1-mE)$, $I^*=mS^*F^*$ and $b=z^*/I^*$. This is an endemic equilibrium with $bI^*=z^*$. Take the state $s=E/G(z)$, $y=I/I^*=z/z^*$, and let $m\to1$. Then $(1-m)/S^*\to F^*$, $s'\to F^*+sG(z)=1$, $y'=sF(z)/F^*$ and $I^*/S^*\to F^*$. Hence
\[ \frac{V'-V}{S^*}\to1-s+\ln s+F^*(y'-\ln y'-y+\ln y). \]
Here $F^*y'=sF(z)=s-E$, so the terms without logarithms add up to $1-E-F^*y=F^*(1-y)$. The logarithms are
\[ \ln s-F^*\ln s-F^*\ln\tfrac{F(z)}{F^*}+F^*\ln y=-E\ln\tfrac{G(z)}E-F^*\ln\tfrac{F(z)}{F^*}+F^*\ln y . \]
The sum is $\KL(F^*\|F(z))-F^*g(y)=\Phi(z;z^*)>0$. So $V$ increases at this state for $m$ close to 1, and by continuity also for small $k>0$.

(iii) Let $z=z^*(1+u)$ with $u\to0$. Then $\KL=F^*a^2u^2/(2(1-F^*))+o(u^2)$ and $F^*g=F^*u^2/2+o(u^2)$. This gives the necessary condition. It is not sufficient: let $\chi$ be a smooth cutoff with $\chi=1$ for $z\le1-\varepsilon$ and $\chi=0$ for $z\ge1-\varepsilon/2$, and define $F$ by $zF'/F=\chi(z)(1-z)/(1+z)$ and $F=4z/(1+z)^2$ for $z\le1-\varepsilon$. Then $F\le4z/(1+z)^2$ for $z\le1$, so $a^2\le1-F$ holds everywhere. For fixed $z^*$ and $z=1-\varepsilon\to1$ the term $\KL$ is unbounded, while $g(z/z^*)$ stays bounded, so (K) fails for small $\varepsilon$.
\end{proof}

By Lemma \ref{lem:key} mixed-Poisson escape satisfies (K).

\section{A sharp local law}

Now consider one group with an arbitrary generation interval. Let
\begin{equation}\label{gi}
S(t+1)=\Lambda+mS(t)G(\lambda(t)),\qquad \lambda(t+1)=\beta\sum_{\tau=1}^{L}c_\tau\,i(t+1-\tau),\qquad i(t)=S(t)F(\lambda(t)),
\end{equation}
with $\beta>0$ and a probability vector $c$, the generation interval. We write $c=\delta_\tau$ if $c$ is concentrated at $\tau$. At an endemic equilibrium with force $\lambda^*$ let $E=1-F(\lambda^*)$, let $a=\lambda^*F'(\lambda^*)/F(\lambda^*)$ be the elasticity of the infection probability, and
\[ \theta=\frac{1+mE}{1+m}. \]

\begin{theorem}\label{thm:local}
If $|a|<\theta$, the endemic equilibrium is locally asymptotically stable for every generation interval $c$. If $a>\theta$ it is unstable for $c=\delta_2$, and if $a<-\theta$ it is unstable for $c=\delta_1$.
\end{theorem}

\begin{proof}
Linearization shows that the nonzero eigenvalues $q\ne mE$ satisfy
\[ 1=a\,\frac{q-m}{q-mE}\,C(q),\qquad C(q)=\sum_\tau c_\tau q^{-\tau},\qquad |C(q)|\le1\text{ for }|q|\ge1 . \]
On $|q|=1$ the quotient $|q-m|/|q-mE|$ is monotone in $\operatorname{Re}q$ and has its maximum $1/\theta$ at $q=-1$. The right side is analytic in $|q|>1$ and vanishes at infinity. By the maximum principle its modulus is at most $|a|/\theta<1$ for $|q|\ge1$, so there is no such eigenvalue. For $c=\delta_2$ the polynomial $q^2(q-mE)-a(q-m)$ equals $a(1+m)-(1+mE)>0$ at $q=-1$ and tends to $-\infty$ for $q\to-\infty$, so it has a root below $-1$. For $c=\delta_1$ the polynomial $q(q-mE)-a(q-m)$ equals $1+mE+a(1+m)<0$ at $q=-1$, so it has a root below $-1$.
\end{proof}

Since $\sqrt E\le(1+E)/2\le\theta$, this agrees with Theorem \ref{thm:K}(iii).

\begin{corollary}[Poisson escape is the borderline]\label{cor:poisson}
Let $F(z)=z-\gamma z^2+o(z^2)$ and $zF'(z)/F(z)=1-\gamma z+o(z)$ as $z\to0$. Mixed-Poisson escape with finite second moment, scaled to mean 1, has $\gamma=\EE[\Th^2]/2\ge1/2$, with equality only for Poisson escape. If $\gamma<1/2$, there are $m,b$ for which the SEIR map
\begin{equation}\label{seir}
S'=1-m+mSG(bI),\qquad X'=mSF(bI),\qquad I'=mX
\end{equation}
has $\R=bm^2>1$ and an unstable endemic equilibrium.
\end{corollary}

\begin{proof}
The first claim is $\EE[\Th^2]\ge(\EE\Th)^2$. For the second, \eqref{seir} is \eqref{gi} with $c=\delta_2$. As $m\to1$, $\theta\to1-F(z)/2=1-z/2+o(z)$, which is less than $a(z)=1-\gamma z+o(z)$ for a small fixed $z$. Every $z>0$ is an equilibrium value of $bI$ for a suitable $b$, with $S^*=(1-m)/(1-m(1-F(z)))$. Then $\R=bm^2=z/(S^*F(z))>1$ for $m$ close to 1, because $S^*\to0$. So Theorem \ref{thm:local} applies.
\end{proof}

The converse does not hold: $\gamma>1/2$ restricts $F$ only near zero and does not imply stability.

\begin{example}\label{ex:min}
Let $F(bI)=\min(bI,1)$ in \eqref{seir}, with $m=9/10$ and $b=10$. Then $\R=81/10$, and the endemic equilibrium is $S=10/81$, $X=71/810$, $I=71/900$, with $bI=71/90<1$. The characteristic polynomial $q^2(q-19/100)-(q-9/10)$ equals $71/100>0$ at $q=-1$, so the equilibrium is unstable. The function $F$ is concave and increasing, so concavity is not enough for stability.
\end{example}

\begin{example}
Let $k=0$ in \eqref{gen} and let contacts be reduced when prevalence is high, $F(z)=1-\exp(-ze^{-z})$, with $m=0.9$ and $b=60$, so $\R=54$. The endemic equilibrium has $z^*\approx3.1713$ and $a\approx-2.03$, which is below $-\theta\approx-0.941$, so it is unstable. The computed orbit is a 3-cycle.
\end{example}

\section{Loss of immunity}

Let a recovered individual lose immunity with probability $\nu$ per step. With $R=1-S-I$ the SIRS map is
\begin{equation}\label{sirs}
S'=1-m+mSe^{-bI}+m\nu R,\qquad I'=mS(1-e^{-bI})+mkI,\qquad 0\le k<1 .
\end{equation}

\begin{theorem}\label{thm:slow}
Let $\R=bm/(1-mk)>1$. Let $I_0$ be the endemic value of $I$ for $\nu=0$, let $\psi(z)=z^{-2}-\tfrac14\sinh^{-2}(z/2)$ and $c_0=(1-mk)I_0b^2\psi(b)$. If
\[ 0\le\nu\le1\quad\text{and}\quad\nu<\frac{(1-m)\min(1-m,c_0)}{4(2+b)}, \]
the unique endemic equilibrium of \eqref{sirs} is stable and attracts every orbit in the simplex with $S(0),I(0)>0$. For every $\nu\in[0,1]$ it is locally asymptotically stable.
\end{theorem}

\begin{proof}
\emph{Equilibrium.} With $h_b(I)=(1-e^{-bI})/I$ an endemic equilibrium satisfies $S=(1-mk)/(mh_b(I))$ and $R=m(1-k)I/(1-m(1-\nu))$. The sum $S+I+R$ increases in $I$ and does not increase in $\nu$. So the equation $S+I+R=1$ has at most one solution, it has one if and only if $\R>1$, and $I^*\ge I_0$.

\emph{Global stability.} Let $V$ be as in Theorem \ref{thm:K}, $s=S/S^*$, $E=e^{-bI^*}$ and $G=e^{-bI}$. Write $s'/s=\mathcal A+\Delta$ with $\Delta=m\nu(R-R^*)/S$ and $\mathcal A=(1-m+m\nu R^*)/(S^*s)+mE\,(G/E)$. By concavity of the logarithm, $-\ln(\mathcal A+\Delta)\le-\ln\mathcal A-\Delta/(\mathcal A+\Delta)=-\ln\mathcal A-m\nu(R-R^*)/S'$. With this the computation of \eqref{dVsir} gives
\[ V'-V\le-(1-m)S^*g(s)+mS^*\,\Phi+m\nu(R-R^*)\frac{S'-S^*}{S'} . \]
Let $u=S-S^*$ and $v=I-I^*$. As $g(s)\ge(s-1)^2/(2\max(1,s))$ and $S,S^*\le1$, the first term is at most $-(1-m)u^2/2$. As a function of $I$, $\Phi$ vanishes to first order at $I^*$, and $\Phi''=-F^*(\ln h(bI))''=-F^*b^2\psi(bI)$, where $\psi$ is decreasing. So the second term is at most $-mS^*F^*b^2\psi(b)v^2/2\le-c_0v^2/2$, because $mS^*F^*=(1-mk)I^*$. Finally $S'\ge1-m$, $|R-R^*|\le|u|+|v|$ and $|S'-S^*|\le(2+b)(|u|+|v|)$, so the last term is at most $2\nu(2+b)(u^2+v^2)/(1-m)$. The sum is negative outside the equilibrium. Since $V$ is infinite on $S=0$ and on $I=0$, all orbits stay in compact subsets of the interior and converge.

\emph{Local stability.} Let $z=mbS^*E$, which is less than $1-mk$, and $F=1-E$. The linearization has determinant and trace with
\begin{align*}
\det&=m(E-\nu)(z+mk)+mF(z+m\nu)<m-m\nu(1-mF)-m^2kF<1,\\
1-\operatorname{tr}+\det&=(1-mk)(1-mE+m\nu)-z(1-m+m\nu)+m^2F\nu>(1-mk)mF>0,\\
1+\operatorname{tr}+\det&\ge(1-m\nu)(1+mk)>0 .
\end{align*}
These are the Jury conditions.
\end{proof}

\begin{example}[immunity of fixed length]\label{ex:sirs}
Let every infected individual be infectious for one step and then immune for exactly two steps, without mortality: $S\to I\to R_1\to R_2\to S$ with $S+I+R_1+R_2=1$ and escape probability $e^{-bI}$. Then $\R=b$, and the endemic equilibrium is unstable for every $\R>3+e/(e-1)\approx4.582$.

Let $t=bI^*$, $E=e^{-t}$, $F=1-E$ and $a=tE/F$. After division by the root 1, which belongs to the conservation law, the characteristic polynomial is $p(q)=q^3+(F-a)q^2+Fq+F$. We have $p(0)=F>0$ and $p(-F)=FE(1-t)<0$ for $t>1$, so there is a real root in $(-F,0)$. The product of the moduli of all three roots is $F$, so the other two have a product of moduli larger than 1. At the equilibrium $S^*=1/(1+3F)$ and $I^*=FS^*$, so $b=3t+t/(1-e^{-t})$. This increases in $t$ and equals $3+e/(e-1)$ at $t=1$.
\end{example}

So the way in which immunity is lost matters. A constant rate gives local stability for all parameters, while a fixed duration can destabilize the endemic level.

\section{Scope and open questions}

The proofs are not formalized. Open are global stability in \eqref{gen} for concave $F$ without (K), global stability in \eqref{sirs} for all rates of loss of immunity, and threshold theorems for incidence $I/N$ with disease-induced death.

The folder \texttt{laif/discrete-epidemic-threshold} of the repository \url{https://github.com/ssenge/LAIF} contains scripts that test the inequalities and theorems on random models and compute the examples.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}